\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=27mm,vmargin=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D47}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={Lossless rank extractors over fixed finite fields},pdfauthor={William Bergamo},
 pdfsubject={Astra Papers 019. Research preprint. Partial Lean verification. No peer review.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\F}{\mathbb F}

\newcommand{\im}{\operatorname{im}}

\allowdisplaybreaks[1]
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\EE}{\mathbb E}
\newcommand{\loss}{\operatorname{loss}}
\newcommand{\spanlin}{\operatorname{span}}
\newcommand{\1}{\mathbf 1}
\fancypagestyle{opening}{\fancyhead{}}
\begin{document}
\thispagestyle{opening}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 019 \quad / \quad PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink}Lossless rank extractors over\\[1mm] fixed finite fields\par}
  \vspace{4mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 28 December 2026 \quad / \quad Version 1\par}
\end{center}
\begin{abstract}
We construct a short list of linear maps from $m$ coordinates
to $d$ coordinates over any fixed finite field. For every fixed
$\gamma>0$ the construction takes deterministic polynomial time
in $m$, including when $d$ grows with $m$. For each $d$-dimensional
subspace a fraction at least $c_\gamma d^{-\gamma}$ of the maps
preserves the full dimension. This gives the success fraction
asked for in Question~5 of Guo, Raj, Shangguan and Zhang, with
polynomial list size and construction time. The list can have
length linear in $m$ times a polynomial in $\min(d,m-d)+1$.
It works over every extension of the field. The binary construction
works also in characteristic zero and admits a simultaneous version
with the minimum possible number of rows for any fixed number of
spaces. The key step corrects a matrix on both sides and reuses
random bits for observations made at different times.
\end{abstract}

\section{How often can a short list preserve rank?}
Take the three maps that drop one coordinate of a binary triple.
Every plane in three-dimensional space survives at least one of
them. The plane $x_3=0$ survives only the map dropping the third
coordinate. The plane $x_1+x_2+x_3=0$ survives all three, since
any two bits determine the third. The list is fixed before we
know which plane will be tested.

In $m$ dimensions the same recipe gives $\binom md$ maps to $d$
coordinates. A basis matrix of any $d$-space has a nonzero minor
of order $d$, so some map works. For a coordinate space only one
works. Taking all linear maps instead gives a good fraction,
at least $1/4$ over the binary field, at the price of an even
larger list. Can we keep a substantial fraction without enumerating
an exponential number of choices?

\paragraph{The question.}
Guo, Raj, Shangguan and Zhang~\cite[Definition~1.1 and Section~7,
item~5, p.~37]{GRSZ} ask for explicit weak lossless rank extractors
over a constant field with success fraction at least $2^{-o(d)}$.
Their parameters $(k,r)$ are our $(m,d)$. If $n$ counts the
listed maps and $L$ bounds the number that fail on any given
space, their fraction is $1-L/n$. We bound that fraction from
below by $c_\gamma d^{-\gamma}$ for every fixed $\gamma>0$,
with the list allowed to depend on $\gamma$. This answers
the fraction question since $\log d=o(d)$. Their definition
allows time polynomial in the output length and the question
does not specify a size cap. We require both list length and
construction time to be polynomial in $m$. We work with
the weak condition, which counts failed indices. A strong
extractor would control the sum of all dimension losses.
We do not prove a constant success fraction at exact width.

\paragraph{Comparison.}
Goyal and Guruswami~\cite[Theorems~16 and~20]{GG} give small-field
dispersers of length $O(md^2)$ and $O(md^3)$ with a rank-dependent
preprocessing cost. Dispersal guarantees at least one successful
index. We allow a larger polynomial in $d$ in exchange for many
successful indices and joint polynomial time. We use their two
rounds of folded evaluation in the length refinement.

Indeed their method already yields a constant success fraction
on base-field spaces if we allow preprocessing depending
arbitrarily on $d$ and the field order $q$. The proof of
Corollary~15 of~\cite{GG} bounds mean outer loss by $2/3$,
so at least a third of the outer indices succeed. For the bounded
exceptional lengths at fixed field and rank use the identity as
the outer map. On the
remaining $s$ coordinates, with $s$ bounded in terms of $q,d$,
a uniform matrix succeeds with probability at least $1/4$ on
a fixed $d$-space. A Chernoff bound and union bound over
$\le q^{sd}$ bases give a list of $O_q(sd)$ matrices with
success fraction at least $1/8$ everywhere. Exhaustive search
finds one in time depending only on $q,d$. The fractions
multiply for the composed list. Our polynomial time bound
includes this part of the task even for growing $d$.

Guo et al.~\cite[Theorem~5.1 and Section~7, item~5]{GRSZ} describe a reduction whose
reported fraction in this regime is $2^{-O(d\log\log d)}$.
Cohen, Doron and Goldgraber~\cite[Corollaries~4.8 and~4.9]{CDG}
give strong designs and condensers with a different dependence
on field size. Their exact-rank guarantee requires a field
growing with the rank. See also Forbes and Guruswami~\cite{FG}
on expansion and condensation, and Chen, Cheraghchi and
Shagrithaya~\cite{CCS} for the related problem on coordinate
subspaces. All costs in this paper are asymptotic. The constants
in our construction are too large for practical enumeration.

\paragraph{Why two sides?}
Imagine a map whose restriction to the unknown space has a
one-dimensional kernel and misses one output direction.
A rank-one addition $ba^\top$ repairs the map if $a$ detects
the kernel and $b$ points outside the old image. If the second
test fails, detecting the kernel alone need not help. For example
adding $e_1 e_2^\top$ to $\operatorname{diag}(1,0)$ leaves rank
one, whereas adding $e_2 e_2^\top$ gives rank two. The proof uses
a higher-dimensional version of these two tests.

First we build constant-size families that allow a small relative
loss when input and output lengths are comparable. A tree reduces
the ambient length. To eliminate the last losses we repeatedly
correct a matrix, observing its kernel and the annihilator of its
image through shorter maps. Hidden directions can return after
later corrections. We therefore send additional rows of older
observations at increasing delays. Each delay uses a window of
a shared random string. We bound failure by conditioning only on
information fixed before the window, which keeps the string short
enough to enumerate.

Theorems~\ref{thm:exact} and~\ref{thm:fraction} give the main
construction. Theorem~\ref{thm:linear} sharpens the length,
and Corollary~\ref{cor:distinct} removes repetitions.
Theorem~\ref{thm:joint} gives the simultaneous binary result.
\section{Results}
Write $\log$ for $\log_2$. A list below is an indexed
multiset, with repetitions counted. If $W\le L^m$ and
$P$ is a matrix on $m$ coordinates, write
\[
  \loss(P,W)=\dim W-\dim P(W)=\dim(W\cap\ker P).
\]
Our algorithms use the dimensions and accuracy parameters
alone. A binary matrix acts by the given zeros and ones
in the field $L$. The same list must work over every field
of characteristic two, even transcendental extensions, and
over every field of characteristic zero.

\begin{theorem}[Fixed number of matrices]\label{thm:constant}
Let $1\le r\le m\le C_0 r$ and $0<\eta<1/2$ with
$r\ge1/\eta$. There is a deterministic construction of a
list of binary $r$ by $m$ matrices such that for every such
$L$ and every subspace $W\le L^m$ of dimension $d\le r$,
\[
                     \EE_P\,\loss(P,W)\le\eta d .
\]
The length is at most $2^{(C_0/\eta)^{O(1)}}$.
The construction is polynomial in $m$ at fixed $C_0,\eta$.
\end{theorem}

By taking $\eta$ sufficiently small we may keep at least
a prescribed fraction of the rank with an arbitrarily high
constant probability, for sufficiently large $r$.
Completing row spaces to dimension $r$ over $\F_2$ before
lifting to characteristic zero gives kernels of codimension
exactly $r$. Their intersections have total dimension at
most $\eta d$ times the list length, a form of strong
subspace design with a bound depending on the test dimension.

\begin{theorem}[More output rows]\label{thm:wide}
For integers $1\le d\le m$, $b\ge1$, put $C=2^{130}$.
There is a list of binary $Cd$ by $m$ matrices such that
for every $L$ as above and every $W\le L^m$ of dimension
at most $d$, some $P$ has
\[
                         \loss(P,W)\le d\,2^{-b}.
\]
The number of bits for a list index is $O(\log(2m/d)+b)$.
The total bit time and space to write the list are at most
$\operatorname{poly}(m)\,2^{O(b)}$.
\end{theorem}

Thus even exponentially small errors in a precision
parameter $b$ require only linearly many additional bits.
The large fixed constant $C$ simplifies the bookkeeping.

\begin{theorem}[Exactly the target number of rows]\label{thm:exact}
For integers $1\le d\le m$ and $b\ge1$ there is a uniform
deterministic construction of a list of binary $d$ by $m$
matrices with
\[
  \forall L\ \ \forall W\le L^m,\quad
      \dim W\le d\ \Longrightarrow\
      \exists P\text{ in the list},\quad \loss(P,W)\le d\,2^{-b}.
\]
Here $L$ ranges over all fields of characteristic zero or two.
The index length is $O(\log(2m/d)+b)$. Construction takes
$\operatorname{poly}(m)\,2^{O(b)}$ bit operations including
all preprocessing. For $b=1+\lceil\log d\rceil$ the loss
is zero. Thus in deterministic polynomial time in $m$ one
can write a list containing an injection on every $d$-space.
For $d=0$ use one empty map.
\end{theorem}

\begin{theorem}[Fraction of good indices]\label{thm:fraction}
For every fixed $\gamma>0$ and $1\le d\le m$, a list of binary
$d$ by $m$ matrices can be constructed
in polynomial time with at least a $c_\gamma d^{-\gamma}$
fraction of its indices injective on each fixed $d$-space
over every field of characteristic zero or two,
where $c_\gamma>0$ depends only on $\gamma$.
\end{theorem}

At zero loss this is the lossless rank disperser property.
A different index may be needed for each space. Fix any finite
field of order $p^u$. The construction for its prime field
works unchanged since our guarantee holds over all extensions.
In particular logarithmically many index bits suffice for
exact injectivity by taking $b=1+\lceil\log d\rceil$ in
Theorem~\ref{thm:exact}. The many-indices version uses a
different choice of lists.

\paragraph{Dependencies.}
We invoke the monotone expansion theorem of Bourgain
and Yehudayoff~\cite{BY}. We give the remaining reduction,
including a search that does not require the numerical
constants in that theorem. Section~\ref{sec:charzero}
transfers the results from characteristic two to
characteristic zero. The same construction with
coefficients in $\F_p$ and $p$-th powers works over all
fields of any one fixed prime characteristic $p$.
The last improvement in list size also uses the effective
Nullstellensatz of Koll\'ar~\cite{Kollar} for a bounded
search on small inputs.

\section{Maps whose images together span a large space}
\label{sec:graph}
We will use the following property over \emph{all} fields.
Individual maps may lose nearly all the rank at this point.

\begin{lemma}\label{lem:spread}
For $1\le q\le m$ and $0<\beta\le1/2$ one can construct
binary $q$ by $m$ matrices $F_1,\ldots,F_N$, where
$N=(m/(\beta q))^{O(1)}$, with
\[
           \dim\sum_{i=1}^N F_i(X)
                  \ge\min\{(1-\beta)q,\dim X\}
\]
for every field $K$ and $X\le K^m$. Construction takes
polynomial bit time in $m,1/\beta$ and the length of the
rational parameters.
\end{lemma}

\subsection{The input from monotone expansion}
Here is the form of the external result we use. By
Bourgain and Yehudayoff~\cite{BY}, Section~1, in particular
Theorem~1.2 and its construction, there is a fixed finite
family of increasing rational fractional linear maps
on the unit interval, clipped to outputs in the unit
interval, such that for every measurable subset of
measure at most $1/2$, the union of its images has
measure at least $1+c$ times its measure, for some
absolute $c>0$. The maps can be taken with denominators
positive and derivatives between $1/2$ and $2$ on the
unit interval. This uses the matrices sufficiently close
to the identity in that construction, together with the
two translations and identity.

Divide the interval into $m$ equal cells. Draw an edge
from cell $i$ to cell $j$ if the clipped image of cell $i$
under a given map intersects cell $j$ in positive length.
Each input has at most three such neighbors and the inverse
Lipschitz bound gives at most three at each output. Endpoint
choices have measure zero. The union graph expands sets of
at most $m/2$ cells by the same factor. For each map order
the edges at each endpoint by the opposite endpoint. Color
each edge by its two local ordinal numbers. This partitions
the graph for that map into at most nine partial matchings.
By monotonicity each matching is a strictly increasing
partial injection. The conversion of monotone graphs
into maps on vector spaces uses leading positions, as in
the discussion of dimension expanders in~\cite{BY,FG}.

\subsection{Finding adequate maps without the expansion constants}
At stage $t=1,2,\ldots$ try all integer two by two
matrices with entries bounded in magnitude by $t$,
positive determinant, positive denominator and derivative
in $[1/2,2]$ on the whole interval. The last two tests
need only the endpoints. Discretize and color as above.
Let $D$ be the total number of matchings and $M$ their
sum as adjacency matrices. Identity is present.
Define a real symmetric stochastic matrix $P$ by setting
\[
  P_{ij}=\frac{M_{ij}+M_{ji}}{4D}\quad(i\ne j),
 \qquad P_{ii}=1-\sum_{j\ne i}P_{ij}.
\]
Write $J_m=\1\1^\top/m$ for averaging. Stop when
\begin{equation}\label{eq:gap}
       I-P\succeq\gamma(I-J_m),\qquad \gamma=\frac1{tD^2}.
\end{equation}
This is an exact rational positive semidefiniteness test.
One may take Schur complements at positive diagonal entries,
rejecting a negative diagonal or a zero diagonal with a
nonzero entry in its row. Intermediate entries are ratios
of minors and have polynomial bit lengths by the usual
determinant bound.

For all sufficiently large fixed $t$, clearing denominators
shows that our list includes the given family. If
$0<|A|\le m/2$ at least $c|A|$ neighbors are outside $A$.
Consequently
\[
            \sum_{i\in A,\,j\notin A}P_{ij}
                   \ge h_0|A|,\qquad h_0=c/(4D).
\]
For a nonnegative vector $z$ supported on at most half the
vertices, integrating over the upper level sets of $z_i^2$
and using Cauchy--Schwarz gives
\[
 h_0\|z\|^2
 \le\tfrac12\sum_{i,j}P_{ij}|z_i^2-z_j^2|
 \le\big(2\|z\|^2 z^\top(I-P)z\big)^{1/2}.
\]
For $x$ perpendicular to $\1$ subtract a median of its
coordinates and take positive and negative parts separately.
Each is supported on at most half the vertices. Their
energies sum to at most the energy of $x$ by the edgewise
inequality for squared differences, and their squared norms
sum to at least $\|x\|^2$. The gap is therefore at least
$h_0^2/2=c^2/(32D^2)$. Every sufficiently large fixed
$t\ge32/c^2$ passes, independently of $m$. In particular
the stopping time and the resulting $D$ are bounded by
absolute constants. Each stage costs polynomial time in
$m$ for bounded $t$.

\subsection{Growth over every field}
\begin{proof}[Proof of Lemma~\ref{lem:spread}]
Use as alphabet the matchings just found, their reverses
and identity. Let $\Gamma(A)$ be the set reached by one
letter from $A$. For $|A|\le m/2$, apply \eqref{eq:gap}
to the indicator of $A$ to see that the total mass sent
outside is at least $\gamma|A|/2$. Each vertex receives
at most one unit of mass and identity retains $A$.
Hence $|\Gamma(A)|\ge b_0|A|$ with $b_0=1+\gamma/2$.
For larger sets the complement of the neighborhood has
all its neighbors outside $A$ by symmetry. It has size
at most $(m-|A|)/b_0$ by the small-set inequality.

Put $H=\lceil m/q\rceil$. Use the least nonnegative
integers $s_1,s_2$ with
\[
          b_0^{s_1}\ge H,\qquad b_0^{s_2}\ge m/(\beta q).
\]
After $s_1+s_2$ steps the set of images of $A$ either
has size at least $H|A|$ or omits at most $\beta q$
positions, according as the set at $s_1$ is at most
half the vertices or exceeds half. Form all words of
this length and follow each by each of the $H$ consecutive
block projections to $q$ positions, padding the last one.
These are partial injections. Take their matrices, sending
a coordinate outside the domain to zero. Their number is
at most $H(2D+1)^{s_1+s_2}=(m/(\beta q))^{O(1)}$.

Use for $A$ the distinct first nonzero positions of vectors
of $X$. There are $\dim X$ of them by elimination.
A defined image of a leading position remains the leading
position of the corresponding vector after the word,
since the partial injection is strictly increasing.
It remains leading after projection to the block containing
it. In the first case some block contains at least $\dim X$
reached positions by averaging. In the second the first
full block alone contains at least $(1-\beta)q$.
Within the chosen block different such positions give
independent image vectors. This proves the claimed bound.
\end{proof}

\section{Rank from differentiation}
\label{sec:derivative}
Fix a field $L$ of characteristic two and a basis matrix
$U\in L^{m\times d}$ of $W$. Write $z=(z_1,\ldots,z_N)$
for indeterminates. Put $K=L(z)$, and take the matrices
from Lemma~\ref{lem:spread}. Define
\[
  G(z)=\sum_{i=1}^N z_i F_i,\qquad
  S_j(z)=\begin{bmatrix}
             G(z)U\\
             G(z^{[2]})U\\
             \vdots\\
             G(z^{[2^{j-1}]})U
          \end{bmatrix},\qquad
          e_j=d-\rank_K S_j(z),\quad e_0=d.
\]
Brackets denote coordinatewise powers. The basis matrix
$U$ is the same in every block, with no powers applied
to its coefficients.

\begin{lemma}\label{lem:derive}
For every $j\ge1$ we have
\[
              e_{j-1}-e_j\ge\min\{(1-\beta)q,e_j\}.
\]
\end{lemma}
\begin{proof}
For $x\in\ker_K S_j$ differentiate $S_jx=0$ with respect
to $z_i$ over $L$, using the quotient rule on $K$.
Every block below the first has zero derivative.
Consequently
\[
           S_j\,\partial_i x=-(F_iUx,0,\ldots,0)^\top ,
\]
where the right side is a column of blocks. Thus the
subspace of $\im S_j$ supported on the first block
contains the sum of the $F_i(X)$ there for
$X=U\ker_K S_j$. Since $\dim_K X=e_j$,
Lemma~\ref{lem:spread} applies even though $X$ depends
on $z$. Projection onto the remaining blocks gives a
space of dimension $d-e_{j-1}$, since substitution
$z\mapsto z^{[2]}$ fixing $L$ is injective on the
polynomial ring and preserves which minors vanish.
Subtract this dimension from $d-e_j$.
\end{proof}

Differentiating a vector in the kernel is essential.
Differentiating only the entries of the matrix need
not give columns in its image. We never need to extend
the derivations to a field containing square roots of
the indeterminates.

\subsection{Specializing to a binary list}
Take $E=\F_{2^\ell}$ embedded in an algebraic closure of
$L$. Use a fixed binary basis of $E$. For each $y\in E^N$
write $G(y)$ in this basis to get a binary $\ell q$ by
$m$ matrix $P_y$. Choose $y$ uniformly. For $1\le j\le\ell$,
\begin{equation}\label{eq:eval}
       \EE_y\,\loss(P_y,W)
       \le e_j+\frac{\min\{q(2^j-1),\,d\,2^{j-1}\}}{2^\ell}.
\end{equation}
Indeed, $S_j(y)$ is obtained by taking linear combinations
of the rows of $P_y U$ over the algebraic closure. In each
block the coefficients are the corresponding powers of
the basis elements. Thus its rank is at most
$\rank_L(P_y U)$.

Take a nonzero minor of $S_j$ of order $d-e_j$,
using $1$ in rank zero. Its total degree is at most
$q(2^j-1)$ by summing the row degrees and at most
$d\,2^{j-1}$ by the maximum row degree. Its multiplicity
at each $y$ bounds the drop in rank from the generic
value. To see this, take invertible constant column
operations on the minor to put a basis of its specialized
nullspace last in the new coordinates. Every entry of
each corresponding column vanishes at $y$, so the lowest
total degree in the translated determinant is at least the
nullity of the minor there.

For completeness, the mean multiplicity of a nonzero
polynomial of total degree $D_0$ on $E^N$ is at most
$D_0/|E|$ even for coefficients outside $E$.
Induct from the univariate root bound. If the last variable
has degree $s$ with leading coefficient $f$ in the other
variables, fix the other coordinates at $v$ and choose a
monomial of lowest degree $t$ in $f(v+X)$ with nonzero
coefficient. The corresponding coefficient in the full
translation in those variables is a polynomial of degree
$s$ in the last variable. Each joint multiplicity at
$(v,w)$ is at most $t$ plus its multiplicity at $w$.
Average first over $w$ and use the induction bound
$\EE_v t\le(D_0-s)/|E|$. This proves \eqref{eq:eval}.

\subsection{Quantitative choices}
\begin{proof}[Proof of Theorem~\ref{thm:constant} in characteristic two]
Let $\epsilon=\eta/8$, $\ell=\lceil1/\epsilon\rceil$.
First assume $r\ge\ell/\epsilon$. Take
$q=\lfloor r/\ell\rfloor$ and $\beta=\epsilon$.
Use the matrices $P_y$ above, padding the $\ell q$
rows with zeros to $r$. We have
\[
         (1-\epsilon)r\le\ell q\le r,\qquad
         m/(\beta q)\le 2C_0\ell/\epsilon .
\]

First take $d=r$. If $e_\ell\ge (1-\epsilon)q$, every
step in Lemma~\ref{lem:derive} gains at least
$(1-\epsilon)q$, giving
$e_\ell\le r-\ell(1-\epsilon)q\le2\epsilon r$.
Otherwise $e_\ell\le q\le\epsilon r$ directly.
By \eqref{eq:eval} with $j=\ell$ the mean loss is at
most $3\epsilon r$. For any $d\ge r/2$, extend $W$ to an
$r$-space over $L$. Its loss can only increase, so the
original mean loss is at most $6\epsilon d$.

For $d<r/2$, put $j=\lfloor3\ell/4\rfloor$. The number of
steps through $j$ ending with $e_i\ge(1-\epsilon)q$ is at
most
\[
              \frac{d}{(1-\epsilon)q}
               \le\frac{\ell}{2(1-\epsilon)^2}
               \le\frac{128\ell}{225}.
\]
At each remaining step the deficiency at least halves.
Thus \eqref{eq:eval} gives
\[
  \EE_y\,\loss(P_y,W)
   \le d\left(2^{1-(3/4-128/225)\ell}
                             +2^{-1-\ell/4}\right)
   \le \frac{8d}{\ell}\le\eta d .
\]
For the middle inequality each exponential multiplied by
$\ell$ decreases for $\ell\ge16$, and substitution at 16
suffices.

For $r<\ell/\epsilon$ use all binary $r$ by $m$ matrices.
Suppose the rows already sampled span a space of codimension
$k$ on the $d$ columns of $U$. Its preimage under
$v\mapsto vU$ has codimension $k$ over $L$. By choosing
free coordinates there are at most $2^{m-k}$ binary
points in that preimage. Thus for $k>0$ the next row fails
to increase rank with probability at most $2^{-k}$.
The conditional expectation of $2^{k_{\rm new}}-1$ is at
most $(2^k-1)/2$, also true at zero. The resulting mean
deficiency for $d>0$ is at most
\[
       (2^d-1)2^{-r}\le2^{d-r}\le d/r\le\eta d ,
\]
where $2^{r-d}\ge1+(r-d)\ge r/d$. Dimension zero is trivial.

In the first case the list length is $2^{\ell N}$ and
in the second it is $2^{rm}$. Both obey the asserted bound.
The first list can be written by taking all $\ell$-tuples
of binary linear combinations of the $F_i$, one per
basis position of $E$. Hence no field arithmetic beyond
binary operations is required by the constructor. The
auxiliary fields, the subspace $W$ and the minors occur
only in the proof.
\end{proof}

\begin{corollary}\label{cor:half}
For every power of two $m\ge2^{20}$, there is a uniform
list of a bounded number of full row rank binary matrices
with $m/2$ rows and $m$ columns, constructible in polynomial
time, with
\[
                \EE_P\,\loss(P,W)\le2^{-128}\dim W
                     \qquad(\dim W\le m/4).
\]
\end{corollary}
\begin{proof}
Use $\ell=2048$, $q=m/(2\ell)$, $\beta=1/10$ and
$j=3\ell/4$. The number of steps ending with
$e_i\ge(1-\beta)q$ is at most $5\ell/9$. The other steps
at least halve the deficiency. The mean loss divided by
the positive input rank is at most
$2^{-(3/4-5/9)\ell}+2^{-1-\ell/4}<2^{-128}$ by
\eqref{eq:eval}. Complete the row space of every output
to dimension $m/2$ by inserting standard basis vectors
in a fixed order and retaining a basis. This cannot increase
the loss.
\end{proof}

\section{Reducing the length while keeping a small space}
\label{sec:tree}
In this and the next section the lists are binary and are
tested over any fixed field of characteristic two.
The index of a list can encode the independent choices in
its construction. A list bound counts all choices even when
some give equal matrices. The tree used here treats the
choices at different depths independently.

\subsection{A tree with one choice per depth}
Let $K$ be a positive power of two and $A\ge128$ an integer.
On $m=K2^A$ coordinates we construct a list
$\mathcal P(A,K)$ with output length $K2^{\lfloor A/2\rfloor}$,
index length $O(A)$ and
\begin{equation}\label{eq:tree}
       \EE_P\,\loss(P,W)\le 2^{-2A}\dim W
                             \qquad(\dim W\le K).
\end{equation}
Use a complete binary tree of depth $l=\lceil 2A/3\rceil$.
At depth $j<l$ all nodes have length $m/2^j$. Draw one
uniform $T$ from Corollary~\ref{cor:half} for that length.
By fixed binary elimination choose $S$ of the same size
so that the vertical concatenation of $T,S$ is invertible.
Every node at that depth sends its vector $x$ to $Tx$
at the left child and $Sx$ at the right child. Use the
same matrices at that depth. Keep only the outputs at
leaves with at most $l/32$ right moves, stacking their
maps. In particular every choice of index specifies a
linear map on the original input.

\begin{proof}[Proof of the estimate]
Assign a space to every node in the analysis, starting
with $W$. For a node with space $U$ use
\[
       U_{\rm left}=T(U),\qquad U_{\rm right}=S(U\cap\ker T).
\]
Their dimensions add to $\dim U$ since $S$ is injective
on $\ker T$. The sum of the assigned ranks of the retained
leaves is a lower bound for the actual output rank.
Indeed, for the two subtree maps $P_0,P_1$ the rank
of $(P_0 T,P_1 S)$ stacked on $U$ is the rank of
$P_0 T$ there plus the rank of $P_1 S$ on the kernel of
$P_0 T$ in $U$. The latter includes the contribution from
$U\cap\ker T$. Induct from the leaves, taking zero maps
at the discarded leaves.

All assigned dimensions are at most $K$ and all lengths
are at least $K2^{\lfloor A/3\rfloor}$.
Conditional on the choices at smaller depths, every
assigned input at this depth is fixed. The expected
dimension on a right move is at most $2^{-128}$ times
its parent's dimension, and on a left move it never
increases. Along a particular path with $v$ right moves
the expected assigned dimension is therefore at most
$2^{-128v}\dim W$. Sum over the at most $2^l$ discarded
paths. Their total expected dimension is at most
$2^{l-128l/32}\dim W\le 2^{-2A}\dim W$.
This proves \eqref{eq:tree} without an independence
assumption between siblings.

The number of retained leaves satisfies
\[
       \sum_{v\le l/32}\binom lv
       \le 32^{l/32}(1+1/32)^l\le2^{7l/32}.
\]
Each gives $m/2^l$ rows. Thus the log of the output
length divided by $K$, meaning $\log(\mathrm{length}/K)$,
is at most $A-25l/32\le23A/48\le\lfloor A/2\rfloor$.
Pad with zero rows to the stated width. Each depth has a
bounded number of choices. The tree has at most $2^{l+1}$
nodes, so each map and the entire list take at most
$\operatorname{poly}(K)2^{O(A)}$ bit operations to write.
\end{proof}

\subsection{Keeping the total excess bounded}
For $A,K$ positive powers of two we next construct a list
$\mathcal B(A,K)$ with input length $K2^A$, at most
$2^{129}K$ output rows and $O(A)$ index bits. On each
fixed space $W$ of dimension at most $K$, the loss
is at most $K2^{-A}$ except on a fraction below $2^{-250}$
of the list.

If $A\le128$, use the identity. Otherwise $A\ge256$.
Construct the first set of rows as
\[
                  J=B P,\qquad
          P\in\mathcal P(A,K),\quad B\in\mathcal B(A/2,K).
\]
Use all pairs. Set $Y=K2^{1-A/2}$. If $Y<1$ return $J$.
Otherwise $Y$ is a positive power of two. Put
\[
          i=3A/2-1,\qquad j=3A/4-1.
\]
Append to $J$ the rows of
\[
                 H=P_2P_1,\qquad
        P_1\in\mathcal P(i,Y),\quad P_2\in\mathcal P(j,Y),
\]
taking all independent choices. These rows act on the
\emph{original} input. Indeed $Y2^i=K2^A$,
$\lfloor i/2\rfloor=j$, and $j\ge128$.

\begin{proof}[Proof of the recursive bounds]
Let $f(A)$ bound the fraction of failures uniformly in
$K,L,W$. By \eqref{eq:tree} and Markov's inequality,
$\loss(P,W)\le K2^{-A}$ except with probability
at most $2^{-A}$. Conditional on $P$, the recursive
$B$ has loss at most $K2^{-A/2}$ on $P(W)$ except
with probability at most $f(A/2)$. In the successful
case
\[
             X=W\cap\ker J,\qquad
             \dim X\le K2^{-A}+K2^{-A/2}\le Y .
\]
When $Y<1$ this gives exact injectivity. Otherwise,
conditional on this prefix, the expected loss of $H$
on $X$ is at most
\[
          Y(2^{-2i}+2^{-2j})
             =K(2^{3-7A/2}+2^{3-2A})\le K2^{4-2A}.
\]
Here the second tree is used on the image under the
first, of dimension at most $Y$. The loss of the
concatenation of $J,H$ on $W$ is \emph{exactly} the loss
of $H$ on $X$. The loss of $J$ has already been accounted
for in the dimension of $X$. Thus one can take
\[
     f(128)=0,\qquad f(A)=f(A/2)+17\cdot2^{-A}
                                  \quad(A\ge256).
\]
Summation gives $f(A)<2^{-250}$.

The width added at this stage is
$Y2^{\lfloor j/2\rfloor}=K2^{-A/8}$. This gives the bound
$K(2^{128}+\sum_{a\ge8}2^{-2^a/8})<2^{129}K$.
There is just one recursive list. Its index length grows
by $O(A)$ per call with $A$ halving. Hence $O(A)$ bits
suffice, and the total work is
$\operatorname{poly}(K)2^{O(A)}$ as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wide} in characteristic two]
Let $K$ be the least power of two at least $d$ and $A$
the least power of two at least
$\max\{1,b+1,\lceil\log(m/K)\rceil\}$. Embed the input
by zero padding into $K2^A$ coordinates. Use $\mathcal B(A,K)$,
padding the output to $Cd$. The width is sufficient since
$K<2d$. Also $K2^{-A}\le d2^{-b}$. The index bound and
the bit cost follow from $A=O(\log(2m/d)+b)$.
In fact the success fraction for each space exceeds
$1-2^{-250}$, counting all indices.
\end{proof}

\section{Removing every extra output row}
\label{sec:critical}
This section proves Theorems~\ref{thm:exact}
and~\ref{thm:fraction} in characteristic two. Fix
$1\le d\le m$ and let $N$ be the least power of two at
least $m$. For $N=1$ use the identity. Otherwise write
$h=\log N$.

\subsection{Padding and taking a quotient}
Extend any test space of dimension at most $d$ to a
$d$-space $W$ in $L^m$. Set
\[
           E=W\oplus L^{N-d}\ \le\ L^u,\qquad
           u=m+N-d\le 2N .
\]
It will suffice to compress $E$ into $N$ coordinates.
For any proposed $N$ by $u$ binary matrix $[C\ D]$ with
$N-d$ final columns, extend the binary image of $D$ to a
space of dimension $N-d$ by inserting standard vectors in
order. Find a surjective binary quotient $H$ with this
kernel by elimination. Print $HC$, computed over $\F_2$.
Over any extension,
\begin{equation}\label{eq:dummy}
  \dim HC(W)=\dim H([C\ D]E)\ge\dim [C\ D]E-(N-d).
\end{equation}
This holds even when the dummy columns are dependent.
Thus the loss on the original test space is bounded by the
loss on $E$. We design the list without knowing $E$.

\subsection{Adding a correction to a matrix}
Let $\pi$ have $u$ inputs and $N$ outputs. Consider the
two spaces
\[
      X=E\cap\ker\pi,\qquad Y=\pi(E)^\perp\le L^N.
\]
Both have dimension $r=N-\dim\pi(E)$. Orthogonality always
uses the ordinary bilinear pairing. We call $X,Y$ the
right and left radicals of the pairing on $E$ and $L^N$.

\begin{lemma}\label{lem:paired}
Let $A',B'$ have $q$ outputs on the input and output side,
respectively. Put $\pi'=\pi+(B')^\top A'$. The new common
dimension $r'$ satisfies
\[
            r'\le r+q-\dim A'(X)-\dim B'(Y).
\]
If $A'=AP$ and $B'=BQ$, the spaces $X\cap\ker P$ and
$Y\cap\ker Q$ are unchanged by this update.
\end{lemma}
\begin{proof}
For $x\in X'$ we have $(B'y)^\top A'x=-y^\top\pi x=0$
for all $y\in Y$. Thus $\dim A'(X')\le q-\dim B'(Y)$.
Also $X'\cap\ker A'=X\cap\ker A'$. Apply rank-nullity
on $X'$ and $X$. The two invariances follow by evaluating
the correction on the specified kernels on either side.
\end{proof}
The rank may decrease in this lemma. No part of the proof
assumes that the old image survives.

\subsection{What a step must achieve}
For $0\le i\le h$ put
\[
          R_i=N/2^i,\qquad M_i=64R_i.
\]
Start with $\pi_0=0$ and coordinate injections $P_0,Q_0$
from $L^u,L^N$ into $L^{M_0}$. At time $i$ we have binary
matrices $\pi_i,P_i,Q_i$. The two observation matrices
$P_i,Q_i$ have $M_i$ rows each. Write $X_i,Y_i,r_i$ for
the radicals and dimension at $\pi_i$. Aim for
\begin{equation}\label{eq:missed}
 r_i\le R_i,\qquad
 \dim(X_i\cap\ker P_i),\ \dim(Y_i\cap\ker Q_i)
                                      \le R_i/1024 .
\end{equation}
The initial state satisfies these bounds.

At step $i<h$, given \eqref{eq:missed}, let $q$ be $r_i$
rounded up to a multiple of $\max(1,R_i/16)$. Include zero
as a choice. There are at most 17 possibilities, with
$q\le R_i$ and $0\le q-r_i\le R_i/16$. For positive $q$
take $A_i,B_i$ from a fixed-size list mapping $M_i$ inputs
to $q$ outputs. By Theorem~\ref{thm:constant} with
$\eta=1/64$, we may choose them so that the losses on
$P_i(X_i)$ and $Q_i(Y_i)$ respectively are at most $R_i/64$.
Indeed $M_i/q\le1024$ and both dimensions are at most $q$.
If $q<64$, enumerate coordinate subsets instead, since
$M_i$ is then bounded. Some such projection is injective
by a nonzero minor. For $q=0$ use empty factors.

Take the update
\begin{equation}\label{eq:update}
             \pi_{i+1}=\pi_i+(B_iQ_i)^\top A_iP_i .
\end{equation}
Both restricted ranks in Lemma~\ref{lem:paired} are at
least $r_i-17R_i/1024$. Consequently
\begin{equation}\label{eq:contraction}
 r_{i+1}\le q-r_i+34R_i/1024
       \le 98R_i/1024<R_i/8 .
\end{equation}
In particular the dimension bound for the next step
already holds. It remains to construct observations
satisfying the two other bounds in \eqref{eq:missed}.
A fixed small proportional loss at each step could
accumulate to far more than the permitted final loss.

\subsection{Rows sent at later times}
We describe the two sides together. Write $(S_i,Z_i)$ for
$(P_i,X_i)$ or $(Q_i,Y_i)$. A map named on one side
may differ from the map on the other. Fix $s_0=512$.
After the update at step $k$, choose
$T_k$ with $M_k/4=M_{k+1}/2$ rows and $M_k$ columns
to satisfy
\begin{equation}\label{eq:U}
 U_k=S_k(Z_{k+1})\cap\ker T_k,\qquad
 \dim U_k\le R_{k+1}2^{-s_0}.
\end{equation}
This uses Theorem~\ref{thm:constant} with $\eta=2^{-s_0}$
on $S_k(Z_{k+1})$, since its dimension is at most
$R_{k+1}$. Use coordinate subsets when the output length
is below $2^{s_0}$. Include all the rows of $T_kS_k$
in $S_{k+1}$.

Additional rows based on $S_k$ will be included in later
observations. For each
\[
       a\in\{1,2,4,8,\ldots\},\qquad t=k+1+a\le h,
       \qquad z=\lfloor a/2\rfloor ,
\]
include the rows of $D_{k,a}S_k$ in $S_t$. Thus $z$ is
the preceding lag, with zero used before the first one.
The source $U_k$ in \eqref{eq:U} stays fixed. Define
\[
 V_{k,j}=U_k\cap\!\!\!\bigcap_{\substack{a\le j\\a\text{ a power of two}}}
                  \ker D_{k,a},\qquad
 Y_{k,j}^*=R_{k+1}2^{-s_0-16j}.
\]
An empty stack has the entire space as kernel. We ask for
$\dim V_{k,a}\le Y_{k,a}^*$ at the indicated lags. The
corresponding bound at zero is \eqref{eq:U}.

If $y=Y_{k,z}^*<1$, use an empty stack for $D_{k,a}$.
When the previous bound holds the source remaining at
that time is already zero. Otherwise $y$ is a power of
two. Put
\[
     A=7+s_0+16z,\qquad D_{k,a}\in\mathcal P(A,y).
\]
The input length $y2^A$ is $M_k$, exactly as required.
The number of delivered rows is
\[
   y2^{\lfloor A/2\rfloor}
   =R_{k+1}2^{\lfloor(7-s_0)/2\rfloor-8z}
   \le R_{k+1}2^{-2a}=R_t2^{-a}.
\]
At time $t$ there is at most one $k$ for each lag on a
given side. Thus the total additional width is at most
$R_t$. The rows fit alongside the $M_t/2$ immediate rows.
Pad with zeros to $M_t$. All the indicated rows are
included without modification at their scheduled times.
They need not be retained unchanged at subsequent times.

If $V_{k,z}$ is fixed with dimension at most $y$, a uniformly
chosen tree index fails the new bound with probability
at most
\begin{equation}\label{eq:event}
    \frac{y2^{-2A}}{Y_{k,a}^*}=2^{-2A+16(a-z)}
       \le 2^{10-2s_0}2^{-8a}\le 2^{-8a}
\end{equation}
by \eqref{eq:tree} and Markov's inequality. For $a=1$
the exponent on the left is $2-2s_0$ and for $a\ge2$ it
is $-14-2s_0-8a$. The width and probability estimates
remain valid for all integers $s_0\ge128$.

\subsection{Why old losses do not accumulate}
Suppose every delivery through time $t$ has met its bound.
We must control the directions in the \emph{current}
radical that $S_t$ misses, even though the earlier radicals
can change in every step. For $t>0$ form the nested spaces
\[
     F_k=Z_t\cap\bigcap_{j=k+1}^{t}\ker S_j
                    \qquad(-1\le k\le t-1).
\]
Here $F_{-1}=0$ by the initial injection and
$F_{t-1}=Z_t\cap\ker S_t$. For $x\in F_k$ and $k\ge0$,
updates from $k+1$ through $t-1$ vanish on $x$ on this
side of the pairing. Thus $x\in Z_{k+1}$. The rows at
times $k+1,\ldots,t$ give
\[
     S_k(F_k)\subseteq V_{k,t-1-k},
     \qquad F_k\cap\ker S_k=F_{k-1}.
\]
This accounts also for directions seen again and then
lost once more. Rank-nullity gives
\begin{equation}\label{eq:hidden}
       \dim(Z_t\cap\ker S_t)
            \le\sum_{k=0}^{t-1}\dim V_{k,t-1-k}.
\end{equation}
For $j=t-1-k$ write $w=0$ if $j=0$ and otherwise let $w$
be the largest power of two at most $j$. Since $2w\ge j$,
\[
   \dim V_{k,j}\le R_t2^{j-s_0-16w}
                         \le R_t/(2048\cdot 2^j).
\]
Summing yields $R_t/1024$ on each side as required.
The argument only uses earlier steps once their local
bounds have been achieved. It proves by induction that
on every successful prefix all choices for the next step
exist.

\subsection{One string for overlapping intervals}
A separate index for every delivery would be too costly.
Use a uniform tape of $B$ bits per time $1,\ldots,h$.
A delivery ending at $t=k+1+a$ uses its required bits
in a fixed order in the interval
\[
                        (k+1+z,\ t].
\]
Different deliveries may use the very same bits. The
number of bits for each tree is $O(A)=O(a-z)$, since
$z\le a-z$ and $a-z\ge1$. All its individual choices
have power-of-two list lengths, including the lists in
Corollary~\ref{cor:half}. Take $B$ to be the maximum,
over both sides and all nonempty deliveries, of the ceiling
of the actual length divided by $a-z$, or zero if none.
This is computable and bounded by an absolute constant.

Fix the field and the space $E$ before drawing this tape.
At time $i$ complete the deliveries ending there and form
$P_i,Q_i$. On a successful history, make the first choices
in a fixed order for $q,A_i,B_i$ and the two $T_i$ that
meet the local bounds above. Each choice uses only $E$
and the history through time $i$. Use arbitrary legal
choices after failure. This policy defines a branch for
every tape and is used only in the proof. In particular
the polynomial-time algorithm need never test the rank
of an unknown space.

Let $G_t$ denote success through time $t$ and
$g_t=\Pr(G_t)$, with $g_0=1$. For a delivery ending at
$t$, put $v=k+1+z$. Conditional on a tape prefix through
$v$ satisfying $G_v$, its input $V_{k,z}$ is fixed with
the required dimension bound. Indeed $U_k$ was fixed at
step $k$ and all earlier deliveries for this $k$ have
already been received. The bits used for the current
tree are uniform on this conditioning. Thus for its
failure event $J$,
\begin{equation}\label{eq:onesided}
             \Pr(J\cap G_{t-1})\le\Pr(J\cap G_v)
                                     \le 2^{-8a} g_v.
\end{equation}
Conditioning the tree on the later event $G_{t-1}$ could
bias the bits. The first inequality avoids that issue.

There are at most two deliveries per \emph{lag} at each
$t$, one on either side. Lags one and two have the same
duration and must both be counted. Since $v\ge t-a$ and
$g$ is nonincreasing, the union bound gives
\[
 g_{t-1}-g_t\le\sum_{a=1}^t 2\cdot256^{-a}g_{t-a}.
\]
Inductively $g_t\ge(63/64)g_{t-1}$. Indeed if all preceding
ratios were at least $1/2$, then
$g_{t-a}\le 2^{a-1}g_{t-1}$, so the relative loss is at
most $\sum_{a\ge1}2^{-7a}=1/127<1/64$. Hence there is
a successful tape. At every time the probability calculation
uses only earlier bounds, then \eqref{eq:hidden} gives the
new bounds, and then the next ordinary choices are made.

\subsection{Enumeration and cost}
\begin{proof}[Proof of Theorem~\ref{thm:exact} in characteristic two]
Stop at
\[
             \tau=\min\{h,\lceil\log(N/d)\rceil+b\}.
\]
If $\tau<h$, we have $r_\tau\le R_\tau\le d2^{-b}$ on the
successful branch. At $\tau=h$, \eqref{eq:contraction}
with $R_{h-1}=2$ gives $r_h=0$ by integrality. Apply
\eqref{eq:dummy}.

Here is the deterministic list algorithm. All operations
on matrices in the algorithm use $\F_2$.
\begin{enumerate}
\item Compute $N,h,\tau$ and the schedules through $\tau$.
Form the menu of each possible ordinary choice at each step,
including all quotas and the required lists for each quota.
Compute the index lengths of all deliveries and $B$ as above.
\item Enumerate every tape through $\tau$ and every sequence
of ordinary choices. Initialize $\pi_0,P_0,Q_0$ as above.
For $i=0,\ldots,\tau-1$ compute \eqref{eq:update}. For each
side concatenate $T_iS_i$, the prescribed $D_{k,a}S_k$
with $k+1+a=i+1$, and zero padding, obtaining $S_{i+1}$.
\item For each such branch write the $d$ by $m$ matrix
obtained by applying \eqref{eq:dummy} to $\pi_\tau$.
\end{enumerate}
Use fixed-length codes with spare indices assigned to legal
choices. The successful analytical policy occurs among these
branches. Every ordinary menu has a bounded size. Hence the
total number of bits is $O(\tau)=O(\log(2m/d)+b)$.
For every nonempty delivery, $2^A\le M_k\le64N$, so the
tree construction takes polynomial bit time in $m$. There
are at most $2h^2$ deliveries. The stored observations,
quotients and products all have $O(N)$ rows and columns.
The fixed-size lists use only the bounded-ratio construction
with fixed accuracies, including its polynomial-time search
for expansion. Each branch and the common preprocessing thus
take at most $m^{O(1)}$ bit operations and space, up to a
constant and the time to read $b$. With all indices, even
retaining the output takes $\operatorname{poly}(m)2^{O(b)}$
time and space. One may truncate $b$ at $1+\lceil\log d\rceil$
before generating the list.
\end{proof}

\subsection{Many successful indices}
\begin{proof}[Proof of Theorem~\ref{thm:fraction} in characteristic two]
Use Theorem~\ref{thm:wide} first with $b=1+\lceil\log d\rceil$.
The fraction of successful indices on any fixed test space
exceeds $1-2^{-250}$, as shown in its proof. For each
successful index extend the image to dimension $d$ if needed.
Use the padded construction on $Cd$ coordinates, so the
horizon is now $h=130+\lceil\log d\rceil$. This step makes
the fraction depend on $d$ independently of the original
input length $m$.

Fix a dyadic $\delta$ with $0<\delta\le\min(1/2,1-2^{-\gamma})$.
Choose an integer $s_0\ge128$ so large that
$2^{10-2s_0}/127\le\delta/2$. By \eqref{eq:event}
and \eqref{eq:onesided}, the relative probability cost of
all deliveries at one time is at most $\delta/2$ whenever
earlier survival ratios are at least $1/2$.

We now choose ordinary factors randomly in all sufficiently
large steps. This requires eliminating the guess for the
quota. Set
\[
             \eta_A=\delta/1024,\qquad
             \eta_T=\delta\,2^{-s_0-3}.
\]
When $R=R_i\ge4$, $R/4\ge1/\eta_A$ and
$16R\ge1/\eta_T$, perform two successive updates
\eqref{eq:update} with respective quotas $R/2$ and $R/4$
and the same observations $P_i,Q_i$. Draw the four factors
independently using Theorem~\ref{thm:constant} with
parameter $\eta_A$. For a current radical of dimension
$r$, the dimension missed by the observation is still
at most $R/1024$ by invariance in Lemma~\ref{lem:paired}.
In the observed image, test a fixed subspace of dimension
the smaller of the quota $q$ and the image dimension,
chosen before drawing the corresponding factor. Except with
probability at most $64\eta_A$, its loss is at most $R/64$.
On success on both sides, the next radical dimension is
at most
\[
 r+q-2\min(q,r)+2e=|r-q|+2e,\qquad
                  e=R/1024+R/64 .
\]
Starting from $r_i\le R$, the first update leaves dimension
at most $R/2+2e$. The second leaves at most
$R/4+4e=324R/1024<R/2$. Both updates vanish on the
corresponding observation kernels, so the filtration proof
still applies.

Next draw the two $T_i$ independently with parameter
$\eta_T$. Conditional on all earlier choices in this step
succeeding, each misses \eqref{eq:U} with probability at
most $2^{s_0}\eta_T$. Draw these ordinary choices in an
independent portion of block $i+1$, after the state at $i$
is fixed. The total additional conditional failure
probability is at most
\[
                4\cdot64\eta_A+2\cdot2^{s_0}\eta_T
                 =\delta/2.
\]
Charge these failures to time $i+1$. The source $U_i$ is
then fixed by time $i+1$, still before its first delivery
bits. With $G_t$ now also requiring the successful ordinary
choices charged through $t$, the earlier proof yields
$g_t\ge(1-\delta)g_{t-1}$.

Once the size conditions fail, the remaining number of
steps and all their ordinary menus are bounded solely in
terms of $\gamma$. Use the deterministic good-choice policy
from the proof of Theorem~\ref{thm:exact} for these steps,
continuing all deliveries. This includes the final step
where \eqref{eq:contraction} gives exact rank. Enumerate
all choices in this last segment with fixed-length padding.
At least one terminal string matches the policy for each
successful history, costing just a constant factor. The
product of the wide list, all random indices and the
terminal strings therefore gives the stated fraction since
$(1-\delta)^h\ge2^{-\gamma h}\ge 2^{-131\gamma}d^{-\gamma}$.
The product still has polynomial bit cost for fixed $\gamma$.
\end{proof}

\section{Changing the field}
\label{sec:charzero}

\begin{lemma}\label{lem:charzero}
Let $W$ be a $d$-space over a field $L$ of characteristic
zero. There is a $d$-space $\bar W$ in the same ambient
dimension over a field of characteristic two such that
for every integer matrix $P$ of compatible size,
\[
                 \rank(P|_W)\ge \rank(\bar P|_{\bar W}),
\]
where $\bar P$ reduces the entries modulo two.
\end{lemma}
\begin{proof}
Use a valuation ring $R$ in $L$ dominating
$\mathbb Z_{(2)}$, the ring of rationals with odd
denominator. Here are the details of existence, also
covered by the valuation ring lemma~\cite{Stacks}.
Order local subrings containing $\mathbb Z_{(2)}$ by
domination, meaning inclusion with the larger maximal
ideal restricting to the smaller one. Restrict to rings
dominating the initial one. Unions of chains are local,
with the union of the maximal ideals as maximal ideal,
so take a maximal such pair $(R,\mathfrak m)$ by Zorn's
lemma.

For $x\notin R$, the ideal $\mathfrak m R[x]$ must be
the whole ring or localization at a maximal ideal above
it would give a strictly larger dominating pair. Write
$1=\sum_{i=0}^n a_i x^i$ with $a_i\in\mathfrak m$.
Multiplication by $x^{-n}$ and division by the unit
$1-a_0$ make $x^{-1}$ integral over $R$. Hence
$B=R[x^{-1}]$ is a finite $R$-module. The ideal
$\mathfrak m B$ is proper, since otherwise a finite
generating column for $B$ would be fixed by a matrix
of entries in $\mathfrak m$, whereas identity minus
that matrix has unit determinant. By maximality
$x^{-1}\in R$.

For a nonzero-dimensional $W$ take an $m$ by $d$ basis
matrix. Among its nonzero maximal minors choose one
such that every other minor divided by it lies in $R$.
This is possible because for any nonzero ratio either
it or its inverse belongs to $R$. Normalize that row
block to the identity by changing the basis. Every
entry of the result belongs to $R$ by the minor formula.
Reduce it modulo $\mathfrak m$. The identity block
survives, the residue field has characteristic two
and every nonzero minor of the reduced product with
$\bar P$ lifts to a nonzero minor in characteristic
zero. The zero space needs no normalization.
\end{proof}

Apply the lemma to the \emph{final} binary matrices
of each construction interpreted as integer matrices.
The single reduced space works across the entire list.
Every mean, tail or existence guarantee above therefore
persists. In particular it is unnecessary to interpret
binary intermediate elimination steps as elimination
over the reals. This completes the stated theorems.

For a fixed prime $p$ one can instead work over $\F_p$,
using $p^j$ in place of $2^j$ in the formal powers and
the field of order $p^\ell$ for specialization. The
derivative still vanishes on all later blocks. The two
terms bounding the average specialization loss in
\eqref{eq:eval} become
$q(p^j-1)/((p-1)p^\ell)$ and $dp^{j-1-\ell}$, each at
most the corresponding binary estimate. In the small
case a uniform $\F_p$ row has failure probability at
most $p^{-k}\le2^{-k}$ at codimension $k$, so the same
estimate with $2^k-1$ applies. Use uniform base-$p$ digits
in the shared tape. The component lists at random steps have
lengths that are powers of $p$, so this is exact. Convert
lengths to bits for enumeration. All index lengths change
by at most constant factors for fixed $p$. This gives
$\F_p$ lists working over every extension of $\F_p$.

\section{Lists linear in the ambient dimension}
\label{sec:linear}
The polynomial-time result allows a further size improvement.
We use two reductions by folded evaluation, as in Goyal
and Guruswami~\cite[Theorem 20]{GG}. A point to check is
that the input space may already be defined over a field
larger than the field used for evaluation. We will also
need short lists on small inputs with this same property.

\begin{theorem}\label{thm:linear}
For every fixed $\gamma>0$ there is a uniform deterministic
algorithm running in polynomial bit time in $m$ with the
following guarantees. For $0\le d\le m$, let
$s=\min(d,m-d)$. The algorithm writes at most
\[
                       m(1+s)^{O_\gamma(1)}
\]
binary $d$ by $m$ matrices, for $m\ge1$. On each $d$-space
over each field of characteristic zero or two, at least
$c'_\gamma(1+s)^{-\gamma}$ of the indices give full rank.
Here $c'_\gamma>0$ depends only on $\gamma$.
\end{theorem}

\subsection{Small inputs over arbitrary extensions}
\begin{lemma}\label{lem:local}
For $1\le d\le k$ there is a list of $O(kd\log(2d))$
binary $d$ by $k$ matrices. For each extension of $\F_2$
and each $d$-space over that extension, at least $1/128$
of the indices give maps injective on that space.
A list can be found in $2^{O((kd)^2\log(2d))}$ bit operations.
\end{lemma}
\begin{proof}
A uniform binary matrix succeeds with probability
at least $1/4$ on any fixed such space. Indeed the
successive rows, given independence so far, fail with
probability at most $2^{-j}$ with $j$ dimensions still
needed, as in Theorem~\ref{thm:constant}. The product
$\prod_{j=1}^d(1-2^{-j})$ is at least $1/4$, by separating
the first term and summing the remaining failure bounds.

First work over $K=\overline{\F}_2$. Cover the spaces by
at most $2^k$ charts. In each, a basis matrix $U(x)$ has
a fixed $d$ by $d$ identity block on some rows, with
$D=d(k-d)$ free entries $x$ on the other rows. A matrix
$P$ fails exactly on the zero set of
$f_P(x)=\det(PU(x))$, of degree at most $d$.

For a subset $Z\subseteq K^D$ write $H_Z(t)$ for the
dimension over $K$ of the restrictions to $Z$ of polynomials
of total degree at most $t$. Use zero for $t<0$. Put
\[
   \lambda=1-1/(2d),\qquad
   \Phi(Z)=\sum_{t\ge0}\lambda^t H_Z(t).
\]
The potential is at most $(1-\lambda)^{-D-1}=(2d)^{D+1}$
by counting monomials. It is at least one for nonempty $Z$.
For $Z_P=\{x\in Z:f_P(x)=0\}$ we have
\begin{equation}\label{eq:potcut}
          \EE_P H_{Z_P}(t)\le H_Z(t)-\tfrac14 H_Z(t-d).
\end{equation}
Indeed, choose $H_Z(t-d)$ points in $Z$ on which evaluation
at degree at most $t-d$ is surjective. They exist by taking
a basis of point evaluations on the space of restrictions,
since any function vanishing at every point is zero.
For each chosen point take an interpolating polynomial
equal to one there and zero at the other chosen points.
Multiply each by $f_P$. The products at points where
$f_P$ is nonzero are independent on $Z$ and all vanish on
$Z_P$. Taking expectations proves \eqref{eq:potcut}.
Hence $\EE_P\Phi(Z_P)\le(1-\lambda^d/4)\Phi(Z)
\le(7/8)\Phi(Z)$.

Draw $n$ independent matrices. For each chart sum the
potentials of the common zero sets of all sublists,
weighting the deletion of each matrix by $1/16$. The
expected sum over all charts is at most
\[
             2^k(2d)^{D+1}(7/8+1/16)^n .
\]
This follows step by step, with a retained matrix making
a cut and a deleted one leaving the set alone. If a
space has at most $n/128$ successes, deleting just those
indices gives a contribution at least $2^{-n/32}$.
Since $15/16<2^{-1/16}$, take
$n=64(k+(D+1)\lceil\log(2d)\rceil)$ to obtain a list
without such a space.

For the algorithm, enumerate all ordered lists of that
length. For each chart and choice of at most $n/128$
deletions, test whether the retained polynomials have no
common zero. Discard zero polynomials. A nonzero constant
certifies emptiness and an empty collection allows every
point. Otherwise replace each remaining polynomial by its
cube. This preserves the zero set and puts every degree
between 3 and $3d$. By Koll\'ar's effective Nullstellensatz
\cite[Theorem 1.5 and Corollary 1.9]{Kollar}, the zero set
over $K$ is empty if and only if one is a polynomial
combination of these cubes with each product of degree at
most $(3d)^{D+2}$. The bound allows also the one-variable
case. Solve the coefficient equations by binary elimination.
An identity over $K$ implies one over the binary field by
consistency of a binary linear system. Conversely each
certificate works over every extension, including those
with transcendental elements.

There are at most $2^{nkd}$ lists and $2^{k+n}$ tests
per list. With degree bound $B=(3d)^{D+2}$ there are at
most $(B+1)^D$ monomials, and each system has at most
$n(B+1)^D$ unknowns. Determinants can be expanded directly
in this time bound. This proves the asserted bit cost,
including the case $D=0$ where all tests are constant.
\end{proof}

\subsection{Field reduction with a filtration}
\begin{lemma}\label{lem:outer}
For $1\le d\le k$ put $\ell=\lceil\log(16dk+1)\rceil$ and
$K_0=\lceil k/\ell\rceil$. One can construct
$8K_0$ binary matrices of size $2d\ell$ by $k$ in polynomial
time in $k$. On each $d$-space over each extension of
$\F_2$, a fraction at least $7/8$ are injective.
\end{lemma}
\begin{proof}
Take $F=\F_{2^\ell}$ with a fixed binary basis and generator
$\theta$ of its multiplicative group. Pad to length $K_0\ell$
and group the coordinates into $K_0$ elements of $F$,
viewed as coefficients of a polynomial $f$ of degree below
$K_0$. For each of the $8K_0$ starting points
$a_i=\theta^{2di}$, $0\le i<8K_0$, use $a=a_i$ and output
the binary coordinates of
\[
           (f(a),f(\theta a),\ldots,f(\theta^{2d-1}a)).
\]
These are binary linear maps. The field size is at most
$32dk+2$, so searching for a defining polynomial and generator
by exhaustive tests takes polynomial bit time.

Pass to an algebraically closed test field $L$ containing
$F$, extending scalars if necessary. After an invertible
change of coordinates on every $\ell$-tuple the map is
a direct sum of $\ell$ folded evaluations over $L$ with
parameters $(a^{2^j},\theta^{2^j})$, $0\le j<\ell$.
Indeed, for a binary basis $(b_i)$ of $F$ use the matrix
$(b_i^{2^j})_{j,i}$. It converts multiplication by any
$c\in F$ into the diagonal with entries $c^{2^j}$. It is
invertible, since a dependence of its rows would give a
nonzero polynomial $\sum_j c_j X^{2^j}$ of degree less
than $2^\ell$ vanishing on the binary span of the basis.
These changes of coordinates are linear over $L$ and do
not raise any test coefficient to a power.

In the new coordinates let $U_j$ consist of the vectors
of the padded test space vanishing in all components before
$j$. Project $U_j$ into component $j$ and call the resulting
space $V_j$, of dimension $d_j$. Then
$\sum_j d_j=d$, because the kernel of this projection on
$U_j$ is $U_{j+1}$. It suffices to be injective on each
$V_j$. A nonzero input has a first nonzero component and
that component must survive. This filtration avoids paying
the full dimension $d$ separately in each of $\ell$ tests.

For $d_j>0$ take a basis of $V_j$ with distinct leading
degrees $e_1,\ldots,e_{d_j}<K_0$. Use the first $d_j$
evaluation rows and regard $X=a^{2^j}$ as a variable.
Their determinant has degree at most $d_j(K_0-1)$ and is
nonzero. Its coefficient in degree $\sum e_i$ is a product
of leading coefficients times a Vandermonde determinant
on the distinct elements $(\theta^{2^j})^{e_i}$, since
$\theta^{2^j}$ has order $2^\ell-1\ge16dK_0$.

If the entire block fails on $V_j$ at $a_i$, each of the
$d+1$ consecutive windows of $d_j$ evaluations starting
at offsets $v=0,\ldots,d$ also fails. Thus the same
nonzero determinant vanishes at all
$(\theta^v a_i)^{2^j}$. These points are distinct across
all $(i,v)$ by the spacing of the starts, the order bound
and bijectivity of Frobenius on $F$. There are at most
$d_j(K_0-1)/(d+1)$ bad starts for this component. Summing
over $j$ gives fewer than $K_0$ out of $8K_0$.
This last use of overlapping evaluation windows is useful
for the size bound below.
\end{proof}

\subsection{Combining the two size regimes}
\begin{proof}[Proof of Theorem~\ref{thm:linear}]
For the moment work in characteristic two with $1\le d\le m$.
Apply Lemma~\ref{lem:outer} twice, first with $k=m$ and
then with $k=2d\ell_1$, where $\ell_1,\ell_2$ are the two
values of $\ell$. The final width is $2d\ell_2$, and the
number of pairs is at most
\[
                 O(m/\ell_1)\,O(d\ell_1/\ell_2)
                        = O(dm/\ell_2),
\]
since $\ell=O(k)$ for $1\le d\le k$. On a fixed space the
fraction of pairs maintaining rank $d$ is at least $(7/8)^2$.
The second test is made on the image under each successful
first map.

If $\ell_2\le d$, use Theorem~\ref{thm:fraction} on the
remaining $2d\ell_2\le 2d^2$ inputs. Its list length is
polynomial in $d$. Otherwise use Lemma~\ref{lem:local}
with $k=2d\ell_2$. In this case
\[
 d<\ell_2\le 7+2\log d+\log\ell_1,\qquad
                  d,\ell_2=O(1+\log\log(2m)).
\]
For the last implication absorb $2\log d\le d/2$ for
$d\ge16$ and use $\ell_1=O(\log(2m))$. The search time
$2^{(1+\log\log(2m))^{O(1)}}$ is polynomial in $m$.
The length in this case, multiplying the three counts,
is $O(d^3\log(2d)\,m)$. In both cases the full product
is uniform, and the good fractions multiply. All indices
and all intermediate matrices take polynomial space.

If $m-d<d$, run the result just proved at rank $s=m-d$
instead. For each resulting $s$ by $m$ matrix $A$, extend
its row space to dimension $s$ over $\F_2$ and output a
binary quotient of dimension $d$ by that space. If $A$
is injective on $W^\perp$ for a $d$-space $W$, its row
space has dimension $s$ and pairs with $W^\perp$ in full
rank. Hence the row space intersects $W$ trivially and
the quotient preserves $W$. Use the identity or the empty
map when $s=0$. Finally transfer the list of final matrices
to characteristic zero by Lemma~\ref{lem:charzero}.
\end{proof}

The same proof works over every fixed prime field $\F_p$,
using $p$-th powers and field orders $p^\ell$ with
$\ell=\lceil\log_p(16dk+1)\rceil$. In the local search use
$\F_p$ coefficients. The probability of success of a
uniform matrix is still at least $1/4$. The counts and
bit costs change by factors or exponents depending only
on the fixed prime.

\begin{corollary}[Strong blocking sets]\label{cor:blocking}
For $0\le v<m$ one can construct a set of
$O(2^v(v+1)^{O(1)}m)$ nonzero vectors in $\F_2^m$
whose intersection with every codimension $v$ subspace
spans that subspace. The bit cost is polynomial in $m,2^v$.
\end{corollary}
\begin{proof}
Apply the standard reduction~\cite[Section 4]{GG} with
$d=v+1$. Take the union of the nonzero row-space vectors
of the listed matrices. Let $H$ have codimension $v$ and
choose a functional $z$ not in $H^\perp$. Some matrix is
injective on $\spanlin(H^\perp,z)$. Its rows can therefore
be combined into a vector pairing to zero with $H^\perp$
and to one with $z$. This gives a vector in $H$ avoiding
the specified hyperplane of $H$, as needed. Enumerating
all binary combinations uses at most $2^{v+1}$ per matrix.
\end{proof}

\subsection{Removing repetitions}
\begin{corollary}\label{cor:distinct}
The list in Theorem~\ref{thm:linear} may consist of distinct
matrices, up to changing the constants. The same holds for
its fixed-prime version.
\end{corollary}
\begin{proof}
Work over $\F_p$ and suppose $1\le d<m$. Delete matrices of
row rank below $d$ over $\F_p$. These fail on every test
space in characteristic $p$, so the successful fraction
cannot decrease. Let the remaining length be $n$.
If $p^m>4n+1$, process the indices in order. With $a\ne0$
the first row, replace the matrix by two copies whose first
rows are $b$ and $a-b$. Choose $b$ to avoid previously used
first rows for both copies and to make the two rows different.
At most $4(n-1)$ choices are excluded by earlier copies.
The equation $2b=a$ has at most one solution, including in
characteristic two since $a\ne0$. Testing the first $4n+2$
vectors in lexicographic order suffices. Determinant linearity
in that row after restriction to the test space shows that
each old success yields at least one new success.

Otherwise $m$ is bounded in terms of the fixed parameters
because $n$ is polynomial in $m$. Use all matrices, with
success fraction at least $1/4$ by the row argument of
Lemma~\ref{lem:local}. Take a single map for $d=0,m$.
The construction is deterministic. For the characteristic-zero
assertion transfer the final binary list by Lemma~\ref{lem:charzero}.
\end{proof}
\section{A single choice for several spaces}
\label{sec:simultaneous}
The preceding guarantee for each space separately allows
the indices succeeding on two given spaces to be disjoint.
The method of corrections can also be run to handle a
fixed number of spaces simultaneously. The number of
extra rows required has a sharp threshold.

\begin{theorem}\label{thm:joint}
Fix an integer $t\ge1$ and $\gamma>0$. For $1\le d\le m$
put
\begin{equation}\label{eq:width}
       w=\min\{m,\lfloor\log(t(2^d-1)+1)\rfloor\}.
\end{equation}
One can write a list of binary $w$ by $m$ matrices
in deterministic polynomial bit time in $m$, with length
at most $m(1+d)^{O_{t,\gamma}(1)}$. For each field $L$ of
characteristic zero or two and each tuple
$W_1,\ldots,W_t\le L^m$ of spaces of dimension at most $d$,
a fraction at least $c_{t,\gamma} d^{-\gamma}$ of the indices
are injective on \emph{all} the spaces in the tuple.
The constant is positive. In particular two spaces may be
preserved with exactly $d$ rows.

Even an unrestricted list with $w-1$ rows cannot provide
one successful index per tuple. This obstruction already
holds over $\F_2$.
\end{theorem}

The covering number underlying the obstruction is classical,
see Khare~\cite[Theorem~1.2]{Khare} for $w>d$. A common
complement for two binary subspaces of equal dimension was
already known by Tingley~\cite[Theorem~5]{Tingley},
as discussed in Gruica and Ravagnani~\cite[Remark~3.7]{GR}.
Here we give a single short list chosen before the tuple is
known, with a success fraction for every tuple. The lower
bound uses binary spaces, so it concerns a guarantee required
to include those spaces.

\begin{proof}[Proof of the obstruction]
In $w$ dimensions one can cover all binary vectors by
$\lceil(2^w-1)/(2^d-1)\rceil$ linear $d$-spaces.
Here are the details. For $w=d$ take the entire space.
For $d<w<2d$, put $v=w-d$. The $2^v+1$ lines of
$\F_{2^v}^2$ cover all its vectors and have binary
dimension $v$. Append the same $d-v$ coordinates to each
line. The claimed count follows since
$(2^w-1)/(2^d-1)=2^v+(2^v-1)/(2^d-1)$.

For $w\ge2d$ take a binary $d$-space $B$ in
$F=\F_{2^{w-d}}$ and use $B\oplus F$ as the ambient
space. The $2^{w-d}$ graphs of $x\mapsto c x$, $c\in F$,
cover all vectors with nonzero first coordinate.
Cover $0\oplus F$ by induction. The count follows from
\[
  \frac{2^w-1}{2^d-1}=2^{w-d}+\frac{2^{w-d}-1}{2^d-1}.
\]
The total number is at most $t$ by \eqref{eq:width}.
Embed this $w$-space into $m$ dimensions and repeat spaces
as needed. A map with fewer than $w$ rows kills a nonzero
vector there, hence fails on at least one of the spaces.
\end{proof}

\subsection{Random projections at the threshold}
\begin{lemma}\label{lem:jointsmall}
In characteristic two, let $q\ge1$, $k\ge q$ and let
$a\ge0$ satisfy $t(2^q-1)<2^{q+a+1}-1$.
On any given $t$ spaces of dimension $q$
in $L^k$, a uniform binary $(q+a)$ by $k$ matrix is
simultaneously injective with probability at least $2^{-t-4}$.
\end{lemma}
\begin{proof}
A uniform binary rectangular matrix has the largest
possible rank with probability at least $1/4$. For
$k\le q+a$ that already suffices. For $k>q+a$, conditional
on full row rank, the kernel is a uniform binary space
of dimension $k-q-a$. Its extension to $L$ is the kernel
over $L$. Generate this law by repeatedly quotienting by
a uniform nonzero binary vector, using binary coordinates
in each quotient. Invariance under the binary general
linear group gives the asserted uniform kernel law.

If all earlier projections are injective on every space,
at dimension $b$ none of the $t$ images contains more
than $2^q-1$ nonzero binary vectors. Indeed a $q$-space
has a set of $q$ coordinates determining its points.
For $b=q+a+1+j$ with $j\ge1$, the chance of hitting
the union is at most
\[
             \frac{t(2^q-1)}{2^b-1}\le 2^{-j}.
\]
The product of the survival bounds is at least $1/4$.
At $j=0$ the numerator is still strictly less than the
denominator. Choose a binary vector outside the union.
For each of the $t$ binary intersections, a binary linear
functional vanishes there and takes value one at the chosen
vector. Setting all these functionals to one leaves at
least $2^{b-t}$ binary vectors, all nonzero and outside
the union. Thus survival at the final quotient has
probability at least $2^{-t}$. Multiplying all three
bounds gives the lemma.
\end{proof}

\subsection{Simultaneous correction and the last quotient}
\begin{proof}[Proof of the polynomial construction in Theorem~\ref{thm:joint}]
Extend smaller spaces individually to dimension $d$.
Use the identity if $w=m$. Otherwise set $a=w-d$ so
$t(2^d-1)<2^{d+a+1}-1$. We first give a construction when
$t\le2^{a+1}$. This includes every $d\ge\lceil\log t\rceil$.
Indeed for $t\ge2$ and $b=\lceil\log t\rceil-1$ we have
$t\ge2^b+1$, giving $t(2^d-1)+1\ge2^{d+b}$ for $d\ge b$.
The case $t=1$ is immediate. Under $t\le2^{a+1}$ we have
$t(2^q-1)<2^{q+a+1}-1$ at every positive $q$.

Fix the tuple in characteristic two. First stack a constant
number $l$ of independent wide maps from
Theorem~\ref{thm:wide} at exact precision. Choose $l$ with
$t\,2^{-250l}\le1/2$. By the union bound at least half the
indices preserve every space. For each such index pad all
images in the same way, using $N$ the power-of-two ceiling
of $lCd$, with $N-d$ common dummy columns as in
\eqref{eq:dummy}. We now have $t$ spaces $E_j$ of dimension
$N$ in one common ambient space of dimension $u\le2N$.

Run the two-quota construction of
Theorem~\ref{thm:fraction} with the same random choices on
all spaces. Choose $\delta$ as there, and take $s_0\ge128$
large enough that
\[
              t\,2^{10-2s_0}/127\le\delta/2.
\]
Use $\eta_A=\delta/(1024t)$ and
$\eta_T=\delta\,2^{-s_0-3}/t$. Stop as soon as one of the
three large-step conditions in that proof fails. The
stopping time $i$ depends only on the parameters. Its
remaining budget $R=R_i$ is bounded in terms of $t,\gamma$
alone, including when $i=0$.

For clarity, success through each time now requires all
the inequalities for each space separately. Conditional
on a good prefix, the two quotas are fixed, and each
ordinary factor is tested on at most $t$ fixed spaces
before drawing it. The sum of the failure bounds for
the six factors is at most
$t(4\cdot64\eta_A+2\cdot 2^{s_0}\eta_T)=\delta/2$.
For each lag the failure bound \eqref{eq:onesided} gains
a factor of at most $t$ by conditioning at the same
earlier time for all spaces. The later bounds on hidden
directions and on both contractions hold for each space.
Thus survival to $i$ has probability at least
$(1-\delta)^i=\Omega_{t,\gamma}(d^{-\gamma})$.
On survival the common matrix $\pi$ has deficiency
at most $R$ on every $E_j$. Its values on the different
spaces can have different ranks.

Set $q=\min(N,tR)$ and take a binary $q$ by $N$ map $Q$
from Theorem~\ref{thm:linear}. Apply that guarantee to
the sum of the $t$ spaces $\pi(E_j)^\perp$, of dimension
at most $q$. In this and the next invocation extend a
smaller sum to the requested dimension before drawing
the new independent index. A fraction bounded below by a positive constant
depending only on $t,\gamma$ succeed. Complete every row
space to dimension $q$ and form a binary quotient $H$ by
it with $N-q$ outputs. On success
\[
            H\pi(E_j)=L^{N-q}\qquad (1\le j\le t).
\]
Indeed the row space of $Q$ together with $\pi(E_j)$
spans $L^N$, as their annihilators intersect trivially.
Consequently
\[
             F_j=E_j\cap\ker(H\pi)
             \quad\text{has dimension }q .
\]
This choice of quotient makes the last dimensions equal
on all spaces.

Apply Theorem~\ref{thm:linear} again, now at rank
$q'=\min(u,tq)$ on the input side, to obtain a map $J$
with $q'$ outputs. A constant fraction preserve
$\sum_j F_j$. For each index use every binary $(q+a)$ by
$q'$ matrix $G$ and append $GJ$ beneath $H\pi$.
By Lemma~\ref{lem:jointsmall}, on good earlier choices a
constant fraction preserve every $F_j$ on these additional
rows. Thus the combined $(N+a)$ by $u$ matrix is injective
on each $E_j$. Its dummy columns have full rank $N-d$.
Use the quotient in \eqref{eq:dummy} on these columns,
with $d+a$ final outputs. For arbitrary unsuccessful
indices, complete the dummy column space as usual.

All choices in this proof are enumerated, including the
common tape. The numbers $q,q'$ are bounded by constants,
so the enumeration of $G$ has bounded cost. Both calls to
Theorem~\ref{thm:linear} handle individual spaces, and
are independent of any unknown tuple. The enumeration
is polynomial in $m$ and the successful fractions multiply.
This proves the polynomial construction for $t\le2^{a+1}$.
We address the other case and the list length together.
\end{proof}

\subsection{The list length}
Use the two folds from Section~\ref{sec:linear} with
$8tK_0$ starts, $\ell=\lceil\log(16tdk+1)\rceil$ and
the same $2d$ rows over the extension at each start.
The $2d$-row blocks, with overlapping windows inside each
one, remain disjoint since $2^\ell-1\ge16tdK_0$.
A union bound over the $t$ spaces gives at least $7/8$
joint success per fold. The pair count is $O_t(dm/\ell_2)$.
For $\ell_2\le d$ and $t\le2^{a+1}$ use the polynomial construction just
proved on $2d\ell_2$ inputs. This gives
$m(1+d)^{O_{t,\gamma}(1)}$ indices.

Otherwise either $\ell_2>d$ or $d<\lceil\log t\rceil$.
In both cases $d,\ell_2=O_t(1+\log\log(2m))$.
Here is the simultaneous version of Lemma~\ref{lem:local}
for $k=2d\ell_2$. Use $t$ charts at a time with
$D=t d(k-d)$ variables. For a test with $d+a$ rows,
failure on at least one of the spaces means that every
product of $t$ maximal minors, one for each image, vanishes.
These polynomials have degree at most $td$. At every
point, by Lemma~\ref{lem:jointsmall}, with probability
at least $c=2^{-t-4}$ some product is nonzero.
In the interpolation argument for \eqref{eq:potcut}
multiply each interpolating polynomial by a product
nonzero at its own point whenever possible. The products
can differ across points. The resulting polynomials remain
independent and all vanish on the new failure set.

Take $\lambda=1-1/(2td)$. The expected potential then
contracts by a factor at most $1-c/2$. Weight a deletion
by $c/4$, so the total weighted factor is at most $1-c/4$.
Fix a rational $\rho>0$ small enough that
$(1-c/4)(4/c)^\rho<1$. For
$n=C_t(k+(D+1)\lceil\log(2td)\rceil)$ with $C_t$
a sufficiently large fixed integer, the expected sum over
charts and deletion sets is at most
\[
       2^{kt}(2td)^{D+1}(1-c/4)^n<(c/4)^{\rho n}.
\]
Thus some list succeeds on a fraction at least $\rho$
for every tuple. All constants here can be selected by
testing powers raised to integer exponents. The same
certificate search, with degree bound $(3td)^{D+2}$
after cubing and at most $\binom{d+a}{d}^t$ polynomials
per index, takes $2^{O_t((kd)^2\log(2d))}$ bit operations.
The total time is polynomial in $m$ and the product length
in this case is $O_t(d^3\log(2d)\,m)$.

This completes the proof in characteristic two. In
characteristic zero choose one valuation ring for the
test field and normalize the basis of each space separately
as in Lemma~\ref{lem:charzero}. All reduced spaces have the
same residue field and a common good index works on all
original spaces. This proves Theorem~\ref{thm:joint}.

\paragraph{Limit of the result.}
This polynomial time bound fixes $t$. Both the accuracies
of the constant-size lists and the bounded final enumeration
depend on $t$. It does not justify replacing $t$ by a growing
parameter while keeping the polynomial fixed.

\section{Lower bounds and checks}
\subsection{How many matrices are necessary over extensions?}
The extension-field guarantee allows lower bounds by
specialization. For example, the exact-rank case below
is the familiar Grassmannian obstruction, as in
the conclusion of the proof of Theorem~26 in Fancsali and Sziklai~\cite{FS}.
We give a direct argument allowing several different
rank requirements. It also provides a sharp comparison
for positive loss in some dimensions.

\begin{proposition}\label{prop:rect}
Let $P_i$ be $r_i$ by $m$ matrices over any one field $F$,
with $d\le r_i$ and $1\le k_i\le d$. Suppose the
$(m-d)$ by $d$ array admits pairwise disjoint sets
of cells
\[
          R_i\times C_i,\qquad
          |R_i|=r_i-d+k_i,\qquad |C_i|=k_i .
\]
Then over some field extending $F$ there is a $d$-space
$W$ with $\loss(P_i,W)\ge k_i$ for every $i$.
\end{proposition}
\begin{proof}
For each $i$ form a coordinate projection $P_i^0$ using
first those of the first $d$ positions outside $C_i$,
then the positions $R_i$ in the last $m-d$ coordinates.
Set $P_i(t)=P_i^0+t(P_i-P_i^0)$. We seek a graph with
basis columns $\binom{I_d}{X(t)}$ over the formal series
ring $F[[t]]$, with $X(0)=0$.

In the product of $P_i(t)$ with these columns, order
the columns in $C_i$ last, matching the first columns
to the initial coordinates selected by $P_i^0$.
The leading $(d-k_i)$ by $(d-k_i)$ block is the identity
at $t=0$, so is invertible over formal series. Impose
that the remaining Schur complement vanish, interpreting
it as the whole product for a zero-size leading block.
These equations impose rank at most $d-k_i$. Setting
$t=0$ in the equations with $X$ still a variable matrix
gives exactly the entries of $X$ in $R_i\times C_i$.
Equivalently each equation is the corresponding entry
plus $t$ times a series in $t$ with polynomial coefficients
in $X$, since the leading determinant is $1$ at $t=0$
for all $X$.

Inductively the coefficient of order $s\ge1$ in each
equation can therefore be set to zero by choosing just
the coefficient of order $s$ in the indicated cell.
All other contributions use earlier orders. The cells
are disjoint, so these assignments are consistent.
Use zero in all free cells. This gives a solution over
the Laurent series field $F((t))$.

To specialize to $t=1$ use a valuation ring in this field
dominating the local ring $F[t]_{(t-1)}$. The existence
argument in Lemma~\ref{lem:charzero} works verbatim with
this initial local ring. Normalize the graph by a basis
minor and reduce at the maximal ideal as there. The residue
field contains $F$, and the matrices $P_i(t)$ reduce to
$P_i$. The rank of each product can only drop. This
procedure does not evaluate infinite series at $1$.
\end{proof}

When $r_i=d$, a guarantee of loss below $k$ for some
matrix on each space over all extensions requires more
than
\[
                \left\lfloor d/k\right\rfloor
                \left\lfloor (m-d)/k\right\rfloor
\]
matrices. In particular exact rank requires at least
$d(m-d)+1$. For $m=2d$ and $k=\lfloor\eta d\rfloor+1$,
even a mean loss guarantee $\eta d$ needs
$\Omega(\eta^{-2})$ matrices when $1/d\le\eta<1/2$.
This conclusion uses the extension quantifier.
On the binary field alone a simpler obstruction applies
when $m>d$. For any list of at most $d$ maps take one
nonzero kernel vector from each and extend their span to
a $d$-space. Every map fails injectivity on that space.

\paragraph{Comparison with independent entries.}
If the entries of all $P_i$ are jointly algebraically
independent over a ground field, then for any $d$-space
over any further extension the actual losses $k_i$ satisfy
\begin{equation}\label{eq:dimension}
                 \sum_i k_i(r_i-d+k_i)\le d(m-d).
\end{equation}
Normalize a basis of the space by one maximal minor.
This costs at most $d(m-d)$ elements. Given these elements
each product with $P_i$ has rank $s_i=d-k_i$ and hence
is specified rationally by at most
$s_i(r_i+d-s_i)$ entries. Take independent rows and
columns through an invertible $s_i$ by $s_i$ minor, whose
remaining Schur complement is zero. Another $r_i(m-d)$
entries of $P_i$ determine it from the product, using
the identity block in the basis. Counting transcendence
degrees gives \eqref{eq:dimension}.

Thus if $r_i=d$ for all $N$ matrices, their mean loss on
every space is at most $\sqrt{d(m-d)/N}$ by Cauchy--Schwarz.
When $k$ divides both $d$ and $m-d$ and
$N=d(m-d)/k^2>0$, Proposition~\ref{prop:rect} forces
mean loss at least $k$ on some space for every family,
so this comparison is sharp. The independent entries
are an existence benchmark. They do not specify an
efficient list over a small field.

\subsection{Counterexamples and numerical checks}
\paragraph{Why an extension matters.}
In $\F_2^2\oplus\F_2^2$ take the two coordinate planes
and the graphs of identity and of
\[
                        \begin{pmatrix}0&1\\1&1\end{pmatrix}.
\]
Use any maps onto two bits with these four kernels.
A plane meeting both coordinate planes nontrivially must
be the direct sum of two lines. Meeting the identity graph
then forces the two lines to agree. Meeting the fourth
plane requires the common line to be invariant under
the displayed matrix. It has no binary eigenvalue,
though it has eigenlines over $\F_4$. This is precisely
the four-cell situation in Proposition~\ref{prop:rect}.

\paragraph{Why the small-rank restriction matters.}
For a single output bit on two input bits every matrix
kills at least one of the three nonzero binary vectors.
Every distribution on such maps therefore has mean loss
at least $1/3$ on some one-dimensional space. The
hypothesis on $r$ in Theorem~\ref{thm:constant} cannot
simply be omitted for arbitrary $\eta$.

\paragraph{Reusing choices at different depths.}
In the proof of \eqref{eq:tree} choose instead a family
with mean relative loss at most $2^{-129}$, available
by the proof of Corollary~\ref{cor:half}. Mix it with
probability $2^{-129}$ of projecting onto the first
half and taking the second half as the complementary
output. Each marginal law still meets the $2^{-128}$
requirement. Use a single shared Bernoulli event for
this exceptional projection at every depth. On that
event a line on the final coordinate follows only the
rightmost path and is killed by the retained map.
The mean loss is at least $2^{-129}$, greater than
$2^{-2A}$ for $A\ge128$. The marginal bounds alone
do not justify this reuse.

\paragraph{Finite tests.}
The accompanying programs check specialization, projection
through a quotient, tree sampling, the correction inequalities,
folded evaluation and simultaneous rank on small instances.
For example, the shared-observation calculation can be tested
without constructing a large list. Enumerate the matrices
$\pi,A,B$ on the whole binary plane. Among the $4096$ triples,
$954$ updates $\pi+B^\top A$ decrease rank. The inequality
of Lemma~\ref{lem:paired} still holds for each triple.

\paragraph{Formal verification.}
The accompanying file \texttt{DelayedRank.lean} was checked
with Lean and Mathlib 4.19. It proves Lemma~\ref{lem:paired}'s
rank inequality, the filtration estimate, the numerical
contractions, the survival implication from the recurrence
and injectivity of the last padded map in the single-quota
construction under the local hypotheses.
Observations can be padded to a common dimension for the
formal statement. These checks use only the standard axioms
reported in the accompanying log. The existence of the
component lists, the choice of a good history, the schedule
of deliveries and the time bound are written proofs.

The fraction and size theorems, the simultaneous guarantee
and the other results beyond those local statements are
supported by written arguments. This preprint has not been
peer reviewed. William Bergamo set the research direction,
designed and refined the prompts, redirected the investigations
and requested independent challenges and improvements.
OpenAI Astra produced the mathematical arguments, most of the
text, the code and the formal proofs under his direction.

\end{document}